\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid
  \pdftrailerid{<\pdfmdfivesum file {main.tex}><\pdfmdfivesum file {main.tex}>}
\fi
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amssymb,booktabs,verbatim}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{19,66,100}
\definecolor{teal}{RGB}{0,112,106}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Quantum Entanglement and Error Correction in Tate--Shafarevich Groups},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ct}{\operatorname{CT}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Fr}{\operatorname{Frob}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\mult}{\operatorname{mult}}
\newcommand{\Div}{\mathrm{div}}
\newcommand{\Qm}{\mathcal Q_{-}}

\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}

\newcommand{\1}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\inv}{\operatorname{inv}}

\newcommand{\res}{\operatorname{res}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Fe}{F_{\rm e}^{\rm opt}}
\title[Quantum entanglement in Tate--Shafarevich groups]{Quantum Entanglement and Error Correction\\ in Tate--Shafarevich Groups}
\author{Roy van Rijn}
\subjclass[2020]{11G05, 11R45, 81P45, 94B05}
\keywords{Cassels--Tate pairing, quadratic twist, stabilizer code, cut-rank, quantum erasure}
\begin{document}
\raggedbottom
\begin{abstract}
For every pure qubit stabilizer state we realize four times the entropy
of each subsystem, in bits, as the multiplicity of the cyclic factor of
order four in a two-primary Tate--Shafarevich group modulo its divisible
subgroup. All subsystems use twists of one elliptic curve over one real
quadratic field. The key step is a signed trace formula that raises two
complementary rational Selmer problems by one level. Applied to an
encoding, the multiplicities determine the optimal entanglement fidelity
after each known erasure and the support distribution of undetected
Pauli errors. We prove a transition law for these multiplicities in a
specified prime ensemble. The same ensemble attains the quantum
Gilbert--Varshamov rate with probability tending to one.
Direct sampling of the physical graph by one prime gives finite
height bounds, unconditional and under the generalized Riemann
hypothesis for Dedekind zeta functions.
A separate construction with auxiliary twist
factors gives explicit realizations of the five-qubit, Steane and Shor
codes over the same field. In the five-qubit example every balanced cut
forces rank zero and twelve cyclic factors of order four, exhausting
the two-primary group.
\end{abstract}
\maketitle

\section{One field for all subsystems}

Can the groups attached to a family of elliptic curves record how much
information a quantum code loses when specified qubits disappear?
Consider the five-qubit code encoding one qubit. Entangle its input with
a reference qubit. Each three of the resulting six qubits have entropy
three bits. We will give twelve primes, a real quadratic field $K$ and
an explicit rule assigning a twist $A_X$ to every subset $X$ of the six
qubits. For all twenty triples the rule gives
\[
          \rk A_X(K)=0,\qquad
          \Sha(A_X/K)[2^\infty]\simeq(\Z/4\Z)^{12}.
\]
The smaller cuts have fewer factors of order four. Their multiplicities
also count errors. For example, they give exactly thirty undetected
nontrivial Pauli errors of weight three.

Throughout, $E$ has Weierstrass coefficients $[1,-1,1,-9,-8]$ over
$\Q$ and discriminant $-431$. Write $E^{(d)}$ for its quadratic
twist by $d$. For an elliptic
curve $A/K$ write
\[
 h_K(A)=\mult_{\Z/4\Z}\big(\Sha(A/K)[2^\infty]/\Div\big).
\]
Here $\Div$ is the maximal divisible subgroup. We count cyclic summands
of \emph{exact} order four. A cyclic group of order eight contributes
zero. Put
\[
 \Qm=\{q\text{ prime}:q\nmid862,\ q\equiv3\bmod4,\
                    x^3-x-8\text{ irreducible modulo }q\}.
\]
For a set $U$ of prime labels write $P_U=\prod_{i\in U}p_i$.
All entropies are von Neumann entropies with base-two logarithms.

\begin{theorem}[Simultaneous realization]\label{main}
For every $N\ge1$ there are $2N$ distinct primes $p_i\equiv1\bmod4$
with $(p_i/431)=-1$, indexed by a set $L$ of two labels per qubit,
such that the following holds over $K=\Q(\sqrt{P_L})$.

For every pure stabilizer state on these $N$ qubits choose $N$ basis
columns $I$ in a binary stabilizer generator matrix. If $X'$ denotes
the two labels of each site in $X$, put
\[
       A_X=E^{(-qP_{I\triangle X'})},\qquad m(X)=h_K(A_X).
\]
There is a set of $q\in\Qm$ of relative natural density
$2^{-\binom{2N}{2}}$ on which, simultaneously for every $X$,
\begin{equation}\label{four}
                       m(X)=4S(\rho_X).
\end{equation}
On that set $m(X)=2N$ forces rank zero over $K$ and
$\Sha(A_X/K)[2^\infty]\simeq(\Z/4\Z)^{2N}$.
\end{theorem}

The density specifies one labelled matrix. Other matrices may give the
same entropies. The primes defining $K$ can be chosen before the state,
and $q$ is then fixed across all cuts. Complementary cuts give
isomorphic curves over $K$. We use no hypothesis on finiteness of
$\Sha$.

\subsection*{Why order four appears}
Write a binary matrix in systematic form $[1_I\mid B]$. Its fundamental
graph has parts $I,J$ and cross matrix $B$. We arrange that on every
rational subproduct the first Cassels--Tate pairing is the corresponding
principal submatrix of this graph. For a cut $Y$, use the two supports
$I\triangle Y$ and its complement. An edge lies inside one of these
supports precisely when it crosses the cut. The two twists become
isomorphic over $K$.

The crucial point is that the two rational Selmer groups at level two
supply \emph{all} the classes upstairs at level two. Every such class
has a half at level four. The obstruction to halving again consists of
the two rational first pairings, side by side. Thus the number of
factors of order four is the rank of the symmetric matrix of crossing
edges, twice the rank of the rectangular cut matrix. For a graph state
on this bipartite graph the latter rank is already the entropy. For
general stabilizers we take both Pauli coordinates at each site. This
doubles the cut-rank once more.

\subsection*{Consequences and antecedents}
In the Choi state of an encoding, $R$ will denote the whole reference
and $T$ a set of erased physical qubits. In the paired construction
the formula
\[
 \Fe(T)=2^{-[m(R)+m(T)-m(R\cup T)]/4}
\]
gives the optimal entanglement fidelity. It also leads to an index of
two eight-Selmer images. We recover weight enumerators and transfer
linear rank inequalities to groups of twists. In a prime ensemble
selecting uniform graph states, the normalized multiplicity difference
has two transitions, one at the erasure threshold and the other at
the complementary threshold.

Distance gives a different guarantee. A code of distance $d$
corrects \emph{every} erasure of fewer than $d$ sites. In
Section~\ref{sec:gv} we prove that the same ensemble attains the
quantum Gilbert--Varshamov rate, including its boundary. To control
prime heights we also give a direct sampling rule with a fixed
classical code. Each sign needed for the distance estimate uses
a field of degree 384, independent of the block length.

The separate quantum identities are known. Hein, Eisert and Briegel
\cite[Proposition 3]{HEB} compute graph cut entropies. Gross and Walter
\cite[Theorem 1 and Corollary 3]{GW} treat stabilizer reductions and
information inequalities. The proof of Song and Cao
\cite[Corollary 1, Supplementary Note 1.4]{SC} gives exactly the
paired-coordinate doubling used here. Ganguly \cite[Lemma 8 and
Theorem 9]{Gang} gives the graph rank and a single-dealer access
criterion. Li and Fisher \cite[Theorem 1]{LF} identify supported logical
dimension with mutual information. Mao and Fang \cite[Theorem 2.1]{MF}
prove the optimal fixed-erasure fidelity formula. We give the short
qubit arguments to keep track of the normalizations.

On the arithmetic side, Morgan and Smith \cite{MS,Field} give the
kernel, adjunction and quadratic comparison theorems used below.
Morgan \cite[Proposition 3.3]{Morgan} compares first pairings with
splitting at the old places. The prime variation in \cite[Sections
2--3]{Prescribe} uses a moving transposition with a prescribed row.
Here the moving prime acts by a three-cycle. We need simultaneous
control on overlapping supports, including odd supports, and a passage
from rational first pairings to actual groups over one field.
Sections~\ref{sec:trace} and~\ref{sec:primes} prove these steps.
Section~\ref{sec:explicit} gives a second construction in which a
fixed list of auxiliary primes compensates for the dependence on the
other vertices. It yields the numerical examples.

\section{Complementary twists and the signed trace}\label{sec:trace}

Write $V=E[2]$ and use the canonical identification on two-torsion
under quadratic twisting. The two-division field has group $S_3$ and
quadratic subfield $\Q(\sqrt{-431})$. Indeed the cubic $t^3-t-8$ is
irreducible modulo three and has discriminant $-4\cdot431$. The
element $(3t^2+7t)/8$ is a root of the cubic obtained by completing
the square on $E$. Thus $K$ is disjoint from the two-division field,
and no twist has nonzero rational two-torsion over either field.

\subsection{Rational input}
For this section let $L$ have any size $l\ge1$. The hypothesis we
need on the primes $p_i$ is that there are independent classes
$a_i\in H^1(\Q,V)$ for which
\begin{equation}\label{edgeless}
 \Sel_2(E^{(dP_U)}/\Q)=W_U:=\langle a_i:i\in U\rangle
                  \qquad(U\subseteq L).
\end{equation}
Here $d$ is any product of distinct $-q$ with $q\in\Qm$, including
the empty product. The common local conditions off the $p_i$ are
those for $E^{(d)}$. At $p_i$ there are two transverse lines according
as $i\notin U$ or $i\in U$. We call such a set of primes independent.
Write $B_U(d)$ for the first Cassels--Tate pairing on this space in
the indicated basis, reading $1/2$ as $1\in\F$. The pairing is
alternating since the origin is a rational theta divisor
\cite[Corollary 7]{PS}.

\begin{proposition}[One matrix on all supports]\label{prescription}
Independent sets of every size $l$ can be chosen so that
\[
                     B_U(-q)=H(q)[U]\qquad(U\subseteq L)
\]
for every $q\in\Qm$, with $H(q)$ uniform on the alternating binary
$l$ by $l$ matrices in relative natural prime density. The set
$\Qm$ has density $1/6$ among primes.
\end{proposition}

We prove the proposition in Section~\ref{sec:primes}. The next argument
works on any independent set, even if the simultaneous matrix property
fails. For one support $U$ fix the same $d$ on both sides. Set
\[
 A_+=E^{(dP_U)},\quad A_-=E^{(dP_{L\setminus U})},\quad
 D_j^\pm=\Sel_{2^j}(A_\pm/\Q),\quad D_j=\Sel_{2^j}(A_+/K).
\]
The curves differ by the twist by $P_L$. Identify them over $K$.
Denote restrictions by $i_\pm$ and traces by $t_\pm$, transporting
the minus maps through this isomorphism. Its sign does not affect the
subspaces. If $\sigma$ is the nonidentity automorphism acting on the
plus model, $i_\pm t_\pm=1\pm\sigma$ by summing conjugates.

\begin{theorem}[Signed trace]\label{trace}
In $H^1(K,V)$ we have $D_1=W=\res W_L$. For every $j\ge1$,
\begin{align}
 2D_{j+1}&=i_+D_j^+\oplus i_-D_j^-,\label{traceimage}\\
 0\longrightarrow W\longrightarrow D_{j+1}
 &\xrightarrow{(t_+,t_-)}D_j^+\oplus D_j^-\longrightarrow0
 \quad\text{is exact}.\label{traceexact}
\end{align}
In particular
\begin{equation}\label{read}
 h_K(A_+)=\rk B_U(d)+\rk B_{L\setminus U}(d)
          =l-\dim 4D_3 .
\end{equation}
If this number is $l$, then $A_+(K)$ has rank zero and
$\Sha(A_+/K)[2^\infty]\simeq(\Z/4\Z)^l$.
\end{theorem}

\begin{proof}
We view each tower inside its direct limit. The inclusions of torsion
modules give injections on global cohomology since the quotient modules
have no invariants. The local Kummer condition is vanishing in
cohomology of the curve and is unchanged under these inclusions.
Thus $D_j$ is precisely the subgroup killed by $2^j$ in the limit,
and likewise over $\Q$. Restriction on $H^1(\Q,V)$ is injective by
inflation--restriction.

On two-torsion the traces coincide. Their image lies in
$W_U\cap W_{L\setminus U}=0$ since norms preserve Kummer conditions.
The exact sequence following \cite[(8.4)]{Field} now puts all of $D_1$
in the restriction of the rational Selmer structure with the
\emph{sum} of the two local conditions. That sum is unrestricted at
the $p_i$ and unchanged elsewhere. At each $p_i$ the quotient by
the unramified line is one-dimensional, generated by $a_i$ there.
Subtracting the indicated $a_i$ leaves an element of
$\Sel_2(E^{(d)}/\Q)=0$. Conversely the two restrictions already contain
every $a_i$. This proves $D_1=W$.

The map $i_++i_-$ from the two rational groups is injective at every
level since it is injective on the subgroup killed by two. For
$w\in D_{j+1}$, the traces lie in $D_j^\pm$ because $2^jw\in W$ has
zero traces. We have
\[
                  2w=i_+t_+w+i_-t_-w.
\]
To see that every summand on the right can occur, consider the sequence
with kernel $A_\pm[2]$, middle term $A_\pm[2^{j+1}]$ and quotient
$A_\pm[2^j]$ by doubling, with the point Kummer conditions. These
conditions are exact by the maps on local points. For $u\in D_j^\pm$
and $v\in W$, restriction adjunction gives
\[
              \ct_K(i_\pm u,v)=\ct_\Q(u,t_\pm v)=0 .
\]
Indeed the dual kernel is identified with two-torsion by the principal
polarization, and restriction and norm of points give the local
compatibilities in \cite[Corollary 4.9]{Field}. The left kernel theorem
\cite[Theorem 1.3 and Example 1.4]{MS} says exactly that
$i_\pm u\in2D_{j+1}$. Joint injectivity gives surjectivity of the
two traces together and identifies their common kernel with $W$.

At $j=1$ we get $2D_2=W$ and $D_2\simeq(\Z/4\Z)^l$. Thus $4D_3$
is the direct sum of the two images $i_\pm(2D_2^\pm)$ by
\eqref{traceimage} at $j=2$. These rational images are the radicals
of the first pairings by the same kernel theorem. In fact the second
form upstairs on $W$ is the orthogonal sum of those first forms.
If $2w=x=i_+x_++i_-x_-$ then $t_\pm w=x_\pm$ by uniqueness.
Pair $w$ with $y=i_+y_++i_-y_-$ and apply trace adjunction in the
other direction. This gives
$\sum_\pm\ct_\Q(x_\pm,y_\pm)$ independently of the half chosen.
Here $w$ is the first input of the pairing for
$0\to A_+[2]\to A_+[8]\to A_+[4]\to0$. On either rational side
the first input after adjunction is killed by two. Pulling that
sequence for $A_\pm$ back along $A_\pm[2]\hookrightarrow A_\pm[4]$
gives the four-torsion sequence with its point conditions.
Naturality thus identifies the resulting pairing with the first one.

Finally the direct limit is an extension of $\Sha[2^\infty]$ by
$A_+(K)\otimes\Q_2/\Z_2$, split as abelian groups by divisibility.
A two-primary torsion group of finite two-rank is a sum of finitely
many finite cyclic and Pr\"ufer groups. Indeed its compact dual modulo
two is finite, so lifts of generators generate the dual over $\Z_2$
by successive approximation, and the module structure theorem applies.
The difference $\dim 2D_2-\dim 4D_3$ counts exactly the cyclic factors
of order four. Larger or divisible summands contribute to both terms.
If the difference is $l$, these factors exhaust the two-rank, proving
the last assertion.
\end{proof}

\section{From columns to cuts}

Let $M$ be the column matroid of $G=[1_I\mid B]$ over $\F$ with
columns $L=I\sqcup J$. Thus $r(Y)$ is the dimension of the span of
the columns in $Y$. Write $\bar Y=L\setminus Y$. Take
\[
  H=\begin{pmatrix}0&B\\ B^t&0\end{pmatrix},\qquad
  \mu(Y)=h_K(E^{(dP_{I\triangle Y})}).
\]
Here and below we require the two rational forms on the complementary
supports to be the indicated principal submatrices of $H$, as in
Proposition~\ref{prescription}. We will also allow $d$ to depend on
the unordered pair of supports in Section~\ref{sec:explicit}.

\begin{lemma}[Cut identity]\label{cut}
For every $Y$,
\[
 \mu(Y)=2\rk H[Y,\bar Y]=2\lambda_M(Y),\qquad
 \lambda_M(Y)=r(Y)+r(\bar Y)-r(L).
\]
\end{lemma}
\begin{proof}
Put $I_Y=I\cap Y$, and similarly for $J$. The support $I\triangle Y$
consists of $I_{\bar Y}$ and $J_Y$. Its form has rank
$2\rk B[I_{\bar Y},J_Y]$ since a matrix and its transpose have equal
rank. Add the complementary rank by \eqref{read}. The two rectangular
blocks occupy disjoint rows and columns in $H[Y,\bar Y]$.
Eliminating the identity columns gives
$r(Y)=|I_Y|+\rk B[I_{\bar Y},J_Y]$. Adding its complement proves the
second equality.
\end{proof}

Represent a Pauli operator up to scalar by $(x,z)\in\F^{2N}$,
for the exponents of $X$ and $Z$. Two operators commute when
$x\cdot z'+z\cdot x'=0$. A pure stabilizer state is fixed by a group
of commuting signed Paulis whose label space $\D$ has dimension $N$.
It is self-dual for this symplectic form. Let $\D_X$ denote its
subspace supported in $X$, and abbreviate $S(\rho_X)$ to $S(X)$.
The density matrix is the group average, the rank-one projector
onto the common fixed space. Only elements supported in $X$ survive
the partial trace. The resulting matrix is a scalar times a projector
of rank $2^{|X|-\dim\D_X}$, by taking the trace of the subgroup
average. Hence
\begin{equation}\label{entropy}
                         S(X)=|X|-\dim\D_X .
\end{equation}
For a graph state the space is $\{(x,\Gamma x)\}$ for a symmetric
zero-diagonal adjacency matrix $\Gamma$. Formula~\eqref{entropy}
gives $S(X)=\rk\Gamma[X,\bar X]$. In particular the graph of $H$
itself has $\mu(Y)=2S(Y)$, with one label per vertex.

\begin{proof}[Proof of Theorem~\ref{main}]
Take a generator matrix with row space $\D$, and use row operations
to make the columns in $I$ the identity. Keep both original column
labels at each site. For the set $X'$ of those labels we have
\begin{equation}\label{paired}
 r(X')=N-\dim\D_{X^c}=|X|+S(X)
\end{equation}
by projection and purity. Thus $\lambda_M(X')=2S(X)$. Prescribe
$H(q)=H$ by Proposition~\ref{prescription} and use Lemma~\ref{cut}
with $m(X)=\mu(X')$. The last assertion follows from
Theorem~\ref{trace}.
\end{proof}

\subsection{Inequalities for different twists}
We use $m(X)=cS(X)$ with $c=4$ in the paired construction and
$c=2$ for the bipartite graph itself. Local unitaries preserve each
entropy. In particular applying Hadamard gates on $J$ turns the graph
of $H$ into the uniform superposition on the row space of $G$.
Indeed its generators become translations by the rows and signs
from the orthogonal space.

\begin{corollary}[Rank inequalities]\label{ineq}
All balanced binary linear rank inequalities on disjoint blocks of
sites hold for the corresponding $m$ over the common field.
In particular $m$ is submodular and, writing $AB$ for $A\cup B$ and
\[
 I_m(A:B\mid C)=m(AC)+m(BC)-m(C)-m(ABC),
 \qquad I_m(A:B)=I_m(A:B\mid\varnothing),
\]
we have the Ingleton inequality
\[
 I_m(A:B\mid C)+I_m(A:B\mid D)+I_m(C:D)\ \ge\ I_m(A:B).
\]
\end{corollary}
\begin{proof}
In either case apply \eqref{paired} to the state. Balance means that
for each block the coefficients of terms containing it sum to zero.
Thus the term $|X|$ cancels and the positive scale $c$ preserves the
inequality. Submodularity follows directly by taking sums and
intersections of spans. For Ingleton let $A,B,C,D$ also denote the
four spans. In units of $c$, the first term is the dimension of the
intersection of the images of $A,B$ modulo $C$, at least
$\dim U-\dim(U\cap C)$ for $U=A\cap B$. Use the same estimate
modulo $D$. Since
$\dim(U\cap C)+\dim(U\cap D)\le\dim U+\dim(C\cap D)$, the result
follows.
\end{proof}

The general transfer of balanced inequalities follows the stabilizer
entropy principle of \cite{GW}. The arithmetic assertion concerns this
family with its specified labelling. It imposes no such inequality on
arbitrarily selected elliptic curves.

\subsection{When the multiplicities determine the whole two-primary group}
For the paired construction the Selmer two-rank is exactly $2N$.
This gives a sharp distinction between even and odd numbers of sites.

\begin{theorem}[Saturation]\label{saturation}
For a paired realization with exactly $2N$ prime labels, the following
are equivalent for a cut $X$.
\begin{enumerate}
\item $m(X)=2N$.
\item $|X|=N/2$ and $\rho_X$ is maximally mixed.
\item $\rk A_X(K)=0$ and $\Sha(A_X/K)[2^\infty]\simeq(\Z/4\Z)^{2N}$.
\end{enumerate}
For even $N>0$, saturation at every balanced cut is possible precisely
for $N=2,6$.
\end{theorem}
\begin{proof}
Use $S(X)\le\min(|X|,N-|X|)$, with equality at the midpoint exactly
for a maximally mixed reduction. Now apply \eqref{four} and
\eqref{read}. For the simultaneous assertion put $N=2t$.
All subsets of size at most $t$ have maximally mixed reduction by
partial trace, hence support no nonzero stabilizer. By purity and
\eqref{entropy}, each $(t+1)$-set supports exactly three nonzero
elements, all of full support on that set. For $t\ge2$ a $(t+2)$-set
supports fifteen nonzero elements, forcing $3(t+2)\le15$. When $t=2$,
take two independent elements on a triple. Their sum has full support,
so at every site they have distinct nonzero labels. They anticommute
at all three sites, a contradiction. A Bell pair realizes $t=1$.
For $t=3$ take a five-cycle with a hub joined to every vertex.
Put the hub and two rim vertices on one side. If the two are adjacent,
their cut rows are distinct unit vectors. Otherwise the two rows have
weight two and are distinct. In either case adjoining the all-ones
hub row gives rank three.
\end{proof}

This recovers the even qubit stabilizer cases of the absolute maximal
entanglement problem (compare \cite{HS,HGS}). The conclusion exhausts
the two-primary part, leaving odd-primary groups unrestricted.

\section{Erasure, recovery and error weights}

Let $P$ consist of $n$ physical sites of an $[[n,k]]$ stabilizer
code, $1\le k\le n$, and let $R$ be $k$ reference qubits.
Take the pure Choi state by applying a Clifford encoding isometry
to one half of $k$ Bell pairs. More generally we can use any stabilizer
purification of the normalized code projector with this reference.
An input change of basis is a unitary on $R$ and leaves the relevant
entropies unchanged. Denote the physical stabilizer label space by
$S_0$, and the Choi stabilizer space by $\D$. Then
$\D_R=0$ and $\D_P=S_0$, since the reference is maximally mixed
and the physical marginal is the normalized projector.

For a known erasure $T\subseteq P$ write $V_T$ for the physical
Paulis supported in $T$, modulo phases. Write $\perp$ for symplectic
orthogonality. Set
\[
 \LL_T=(S_0^\perp\cap V_T)/(S_0\cap V_T),\qquad
 \Delta(T)=m(R)+m(T)-m(RT)=ck+m(T)-m(P\setminus T).
\]
Thus $\LL_T$ consists of the logical Paulis admitting a representative
in $T$. Our fidelity convention is overlap with the pure maximally
entangled input after decoding, optimized over all trace-preserving
quantum recoveries.

\begin{theorem}[Known erasure]\label{erasure}
In either realization with $m=cS$,
\begin{equation}\label{lost}
   \ell(T):=\dim\LL_T=I(R:T)=\Delta(T)/c,\qquad
   \Fe(T)=2^{-\ell(T)} .
\end{equation}
In particular the erasure is exactly correctable if and only if
$\Delta(T)=0$. The minimum $|T|$ with $\Delta(T)>0$ is the distance.
\end{theorem}
\begin{proof}
Projection of $\D$ to $P$ is injective and lands in $S_0^\perp$,
hence is onto by dimension $n+k$. It identifies $\D_{RT}$ with
$S_0^\perp\cap V_T$ and $\D_T$ with $S_0\cap V_T$. Subtract their
dimensions using \eqref{entropy} to obtain $k+S(T)-S(RT)$.

After erasure we may supply a maximally mixed replacement for $T$,
which can also be discarded. This channel averages uniformly over
$V_T$ since the average kills every nonidentity Pauli on $T$.
Measuring the syndrome splits this mixture into orthogonal sectors.
Within each sector the errors are uniform on a coset of
$S_0^\perp\cap V_T$. Inverting a representative leaves a uniform
mixture of $h=2^{\ell(T)}$ distinct logical Paulis $U_g$, modulo phase,
since each has the same number of representatives. Decoding achieves
overlap $1/h$ since only the identity has nonzero trace.

For the converse, compose any recovery with the isometric embedding
of the logical space into a fixed syndrome sector given by that
representative. Write $Q_j$ for the resulting Kraus operators and
$b=2^k$. Expanding the maximally entangled vector, the overlap in
this sector is
\[
 \frac{1}{hb^2}\sum_{j,g}|\tr(Q_j U_g)|^2
 \le \frac{1}{hb}\sum_j\tr(Q_j^\dagger Q_j)=\frac1h .
\]
This is Bessel's inequality for the orthonormal matrices
$U_g^\dagger/\sqrt b$. Averaging proves optimality. When $h=1$ the
representative correction works on every input, and exact correction
requires unit overlap. Minimizing the weight of a nontrivial logical
representative gives the last assertion.
\end{proof}

\subsection{The images inside one Selmer group}
The isomorphism types suffice for \eqref{lost}. Marking the Selmer
images gives more information. In the paired construction put
$J_X=4\Sel_8(A_X/K)\subset W$ via the common two-torsion.

\begin{proposition}[Selmer index]\label{index}
There is a fixed identification $W\simeq\D\oplus\D$ carrying $J_X$
to two copies of $\D_X\oplus\D_{X^c}$. In particular
\[
 \codim_W(J_R+J_T)=2\ell(T),\qquad
 \Fe(T)=[W:J_R+J_T]^{-1/2}.
\]
\end{proposition}
\begin{proof}
On the basis coordinates $W_I$ complete $u$ to $(u,B^tu)$, and
on $W_J$ complete $v$ to $(Bv,v)$. The first image is $\D$ and
the second is its ordinary dot-product orthogonal. Swapping the two
Pauli labels at each site in the second image identifies it with
$\D$ by symplectic self-duality, preserving paired supports.
By \eqref{traceimage}, $J_X$ consists of the two rational radicals.
On $I\triangle X'$ the basis component has $u$ supported outside
$X'$ with $(B^tu)_{J\cap X'}=0$. It therefore completes exactly to
$\D_{X^c}$. The other component has $v$ supported inside $X'$ and
$(Bv)_{I\setminus X'}=0$, giving $\D_X$ after the swap. The opposite
support interchanges the roles.

Write $U=P\setminus T$. In each copy the sum in question is
$\D_P+\D_{RU}$, with intersection $\D_U$ between these summands.
Its codimension is
$ n+k-\dim\D_P-\dim\D_{RU}+\dim\D_U=k+S(T)-S(U)$.
This proves both formulas. In the first copy, intersecting $J_{RT}$
with labels supported on $RT$ and projecting modulo $\D_P$ locates
$\LL_T$ inside $\D/\D_P\simeq S_0^\perp/S_0$.
\end{proof}

\subsection{From erasure sets to exact weights}
We count physical Pauli operators up to phase, retaining different
representatives of the same logical class. An undetected nontrivial
error is a zero-syndrome Pauli acting nontrivially on the code.
This distinction matters for degenerate codes.

\begin{theorem}[Weight recovery]\label{weights}
Let $a_j$ count undetected nontrivial errors of weight $j$.
Their enumerator is
\begin{equation}\label{enumerator}
 \sum_{j=0}^n a_j z^j=
 \sum_{T\subseteq P} 2^{|T|-m(T)/c}
                  (2^{\Delta(T)/c}-1)z^{|T|}(1-z)^{n-|T|}.
\end{equation}
Replacing the parenthesized factor by $1$ or $2^{\Delta(T)/c}$
gives the stabilizer or the Pauli normalizer enumerator, respectively.
All three exact support distributions are determined.
\end{theorem}
\begin{proof}
The stabilizer supported inside $T$ has size $2^{|T|-S(T)}$.
The normalizer supported there is larger by index $|\LL_T|$.
Their difference $b(T)$ is the coefficient preceding
$z^{|T|}(1-z)^{n-|T|}$ on the right. Inclusion--exclusion gives
$\sum_{T\subseteq U}(-1)^{|U|-|T|}b(T)$ for support exactly $U$.
Multiply by $z^{|U|}$ and sum. The two other counts follow by the
same inversion.
\end{proof}

This is the support transform underlying quantum weight enumerators
\cite[Theorem 4]{Rains}. For independent errors, each nonidentity
Pauli having probability $p/3$ at a site, the probability of a
nontrivial undetected error is
$\sum_j a_j(p/3)^j(1-p)^{n-j}$, as in \cite[Proposition 5]{ABKL}.
This statistic concerns detection. For independent \emph{flagged}
erasures with probability $p$, the optimal average overlap instead is
\[
 \sum_{T\subseteq P}p^{|T|}(1-p)^{n-|T|}
            2^{-\Delta(T)/c}.
\]
Each erasure has its own recovery because the flag is observed.

\section{A transition in prime density}\label{sec:transition}

Fix $N=n+k$ and the $2N$ primes of Proposition~\ref{prescription}.
Order the labels as two copies of $R\sqcup P$ and let $I$ be the
first copy. Select moving primes by
\begin{equation}\label{event}
 H(q)=\begin{pmatrix}0&\Gamma\\\Gamma&0\end{pmatrix},
 \qquad \Gamma=\Gamma^t,\quad \Gamma_{ii}=0,\quad
                       \rk\Gamma[R,P]=k .
\end{equation}
This is an arithmetic condition on rational first pairings. Within
$\Qm$ its relative density is
\begin{equation}\label{density}
 2^{\binom N2-\binom{2N}2}
          \prod_{i=0}^{k-1}(1-2^{i-n}).
\end{equation}
Indeed, among all labelled graphs the $k$ by $n$ reference block
is uniform, and successive independent rows give the product.
Conditionally $\Gamma$ is a uniform simple graph subject to this
full-rank condition. Its graph state has maximally mixed reference.
The physical marginal is a normalized stabilizer projector of rank
$2^k$ by \eqref{entropy}, so the state purifies an $[[n,k]]$ code.

All probabilities below first take relative prime density for
fixed $n,k$. We then let $n$ grow. In particular $K$ is common to
all cuts and moving primes at a given size. The selection in
\eqref{event} becomes sparse. The height bounds in
Section~\ref{sec:gv} concern a different sampling rule.

\begin{theorem}[Two thresholds and the critical window]\label{transition}
Suppose $k/n\to r\in(0,1)$ in the ensemble \eqref{event}. For a
fixed set $T$ of size $t$ chosen independently of the graph, put
$L_n=\Delta(T)/4$. If $t/n\to x$, then in mean absolute deviation
from the stated limit,
\begin{equation}\label{ramp}
 \frac{L_n}{n}\ \longrightarrow\
       f_r(x)=\min\{2r,\max\{0,r+2x-1\}\}.
\end{equation}
Away from $x_\pm=(1\pm r)/2$, the equality
$L_n=\min\{2k,\max\{0,k+2t-n\}\}$ fails with exponentially small
probability. Along sequences with fixed integer $d=n-k-2t$,
\begin{equation}\label{critical}
 \Pr(L_n=0)\ \longrightarrow\
 \begin{cases}
  \prod_{j=d+1}^\infty(1-2^{-j}),&d\ge0,\\
  0,&d<0 .
 \end{cases}
\end{equation}
For independent erasures of probability $p$ the limit in
\eqref{ramp} holds with $x=p$. Below $x_-$ the probability of exact
recovery tends to one, and above $x_-$ it tends to zero.
If $k=rn+o(\sqrt n)$ and $p=x_-+a/\sqrt n$ for fixed real $a$, then
\[
  \lim\Pr(L_n=0)=\lim\mathbb E\,2^{-L_n}
      =\Phi\left(\frac{-a}{\sqrt{x_-(1-x_-)}}\right),
\]
where $\Phi$ is the standard normal distribution function.
\end{theorem}

\begin{proof}
Work first with an unconditioned uniform simple graph. For a cut of
size $s$ its rectangular matrix has independent fair entries. Write
$e_s$ for its rank deficiency from $\min(s,N-s)$, with the cut
understood. Counting nonzero vectors killed on the smaller side gives
\[
 \mathbb E(2^{e_s}-1)
   =(2^{\min(s,N-s)}-1)2^{-\max(s,N-s)}\le 2^{-|N-2s|}.
\]
This bounds both the mean deficiency and the probability of any
deficiency. Conditioning multiplies the bounds by at most the reciprocal
of the product in \eqref{density}, which tends to one.

Apply the estimate to $T$ and $RT$. Since $L_n=k+S(T)-S(RT)$,
replacing each rank by its maximum gives
\[
 k+\min(t,N-t)-\min(k+t,n-t)=\min(2k,\max(0,k+2t-n)).
\]
The mean absolute error is bounded by the sum of the two expected
deficiencies. Away from the two breakpoints both gaps are linear
in $n$, proving the first claims without any independence between
the two cut ranks.

For fixed $d$ the $T$ cut has gap $2k+d$ and rank $t$ with probability
tending to one. On the event $S(T)=t$, we have $L_n=0$ if and only
if the $(k+t)$ by $(n-t)$ cut of $RT$ has row rank $k+t$.
For $d<0$ this is impossible. Otherwise the unconditioned probability
is $\prod_{j=d+1}^{n-t}(1-2^{-j})$. The reference condition changes
probabilities by $o(1)$.

For independent erasures use the law of large numbers for $t$,
boundedness of $L_n/n$, and the same conditional estimates. At the
lower window the binomial central limit theorem gives
\[
 \frac{t-(n-k)/2}{\sqrt n}
  \ \Longrightarrow\ \mathcal N(a,x_-(1-x_-)).
\]
The band $|t-(n-k)/2|\le n^{1/4}$ has probability tending to zero.
Outside it and within $o(n)$ of the lower threshold with high
probability, both deficiencies vanish except with probability
$o(1)$. Below the band $L_n=0$, and above it $L_n\ge2n^{1/4}$ on
this event. The two limits follow.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8.1cm,y=2.35cm,>=stealth,font=\small]
\draw[->] (0,0)--(1.09,0) node[right] {$x$};
\draw[->] (0,0)--(0,1.27) node[above] {$f_{1/2}(x)$};
\draw[densely dashed,gray] (0,1)--(.75,1)--(.75,0);
\draw[ultra thick,teal] (0,0)--(.25,0)--(.75,1)--(1,1);
\foreach \x/\lab in {0/0,.25/{1/4},.75/{3/4},1/1}
 \draw (\x,0)--(\x,-.045) node[below] {$\lab$};
\node[left] at (0,1) {$1$};
\node[ink] at (.125,.20) {correctable};
\node[ink] at (.47,.90) {partial loss};
\node[ink] at (.88,.65) {full loss};
\end{tikzpicture}
\caption{Lost logical Pauli dimension per physical qubit at rate
$1/2$. The vertical coordinate is a difference of three order-four
multiplicities divided by $4n$.}\label{fig:threshold}
\end{figure}

Figure~\ref{fig:threshold} shows both changes of slope. The lower
threshold agrees with the quantum erasure capacity boundary
\cite{BDS}. Random binary matrices also govern the erasure transition
studied in \cite[(22) and following discussion]{Gullans}. Here the probability measure
is induced by prime density and the observable uses group structures.
The result is for a specified erasure or an independently sampled
one. The estimates do not give simultaneous correction of every set
of a given size.

\section{Prescribing the rational pairings}\label{sec:primes}

We prove Proposition~\ref{prescription} in three steps. First we
choose primes at which switching a local condition contributes a
single independent class. Next we compute the change of a pairing
entry under an additional twist. Finally we choose the primes so that
adding any third vertex leaves the entry unchanged. The last step is
needed because a prescription on the full support alone gives no
control of the forms on smaller supports.

\subsection{Local lines and joint evaluation}
We use the base calculation $\Sel_2(E/\Q)=0$ of
\cite[Section 2, Base vanishing]{Prescribe}. To recall the descent,
in $\Q(t)$ for $t^3-t-8=0$ the maximal order has basis
$1,t,(t^2-t)/2$ of discriminant $-431$. The Minkowski bound is
less than six, three and five are inert, and the three primes over
two are generated by $t-2,(t^2-t-2)/2,(t^2-3t+2)/2$.
In cubic descent by $x-(3t^2+7t)/8$ the norm is square. The good
odd conditions are unramified. At 431 the two factors have different
residual roots and residue degrees one, so an integral abscissa can
give a positive valuation at only one of them, necessarily even.
Negative valuations are even by the monic cubic, and continuity
treats the roots. At two, ordering the roots of $t$ by
$24,13,27\bmod32$, the points with $x=0,2,6$ give even valuations
and odd parts
\[
             (7,5,3),\quad (1,5,5),\quad (5,5,1)\pmod8 .
\]
They generate the local image of size $2|E[2](\Q_2)|=8$.
Consequently only units of square norm remain globally. By unit
rank one and the sign of the norm of $-1$ there is only one possible
nontrivial class. The norm-one unit $13-6t$ has residues $(5,7,3)$
and fails the second-coordinate test at two.

Consider primes $p\equiv1\bmod4$ with $(p/431)=-1$.
By reciprocity they act on $V$ as transpositions. The space
$H^1(\Q_p,V)$ has dimension two with unramified line
$L_p=V/(\Fr_p-1)V$. A ramified twist gives a transverse Kummer line
$M_p$ by \cite[Lemma 2.11]{MR}. Both are totally singular for the same
nondegenerate quadratic refinement by \cite[Lemmas 5.2 and 5.4]{KMR}.
The sum of their generators is nonsingular, so the ramified line
is independent of the unit part. At $q\in\Qm$ a three-cycle has
neither invariants nor coinvariants. Thus $H^1(\Q_q,V)=0$, by the
unramified and tame inertia sequence.

All products of $p$ and $-q$ used here are $1\bmod4$. At two they
give unramified twists with good reduction. At 431 the reduction is
multiplicative of discriminant valuation one and the twists are
unramified. In both cases the Kummer conditions are unchanged
\cite[Lemma 2.10]{MR}. At infinity a transposition acts with equal
kernel and image for $1+\mathrm{conj}$, so $H^1(\mathbb R,V)=0$.
Elsewhere at good odd places off the support the conditions are
unramified.

Switching just $L_p$ to $M_p$ gives a group injecting into $M_p$
by base vanishing. Its dimension is odd by the parity theorem
\cite[Theorem 3.9]{KMR} for the two singular Selmer structures
differing in one line. Write $a_p$ for its generator. On any finite
set of these primes the $a_p$ span the relaxed group by cancellation
of ramification. In the coordinates $L_s\oplus M_s$ write
$\operatorname{loc}_s(a_p)=(A_{sp},\1_{s=p})$. The diagonal is
zero. Reciprocity on $a_p\cup_e a_s$ for the additive Weil pairing
$e$ gives $A_{sp}=A_{ps}$, since all other local terms vanish by
isotropy. Thus the group for support $U$ is the kernel of $A[U]$
in these coordinates. Condition~\eqref{edgeless} is equivalent to
$A=0$ on the selected set. In particular for distinct selected
vertices $i,j$ the class $a_i$ vanishes locally at $p_j$.

Fix representatives of the $a_i$. On the subgroup fixing
$F=\Q(V)$ the simultaneous evaluations fill $V^l$. Indeed
$H^1(S_3,V)=0$ by the normal subgroup of order three with zero
invariants. A proper joint image would be a proper submodule of a
sum of simple copies of $V$, so a nonzero combination of coordinates
would vanish since $\operatorname{End}_{S_3} V=\F$.
Inflation--restriction contradicts independence. We retain the same
image after fixing any finite abelian extension of $\Q$, since the
lost quotient would have trivial conjugation action and $V^l$ has
no trivial quotient.

\subsection{Changes under insertion}
On an independent set put $\beta_{ij}=B_{\{i,j\}}(1)_{ij}$ for $i<j$.
Define changes
\[
 \delta_{k;ij}=B_{\{i,j,k\}}(1)_{ij}+\beta_{ij},\qquad
 v_{ij}(q)=B_{\{i,j\}}(-q)_{ij}+\beta_{ij}.
\]
The following additivity will also let us replace the existential
choice of primes by numerical data.

\begin{lemma}[Additivity]\label{add}
For any independent set, $i,j\in U$, $i<j$, and any allowed $d$,
\begin{equation}\label{offset}
 B_U(d)_{ij}=\beta_{ij}+
    \sum_{k\in U\setminus\{i,j\}}\delta_{k;ij}
                   +\sum_{q\mid d}v_{ij}(q).
\end{equation}
\end{lemma}
\begin{proof}
Compare two twists differing by one factor $p_k$ or $-q$, with
quadratic character $\chi$ written additively. For $x=a_i,y=a_j$
the sum of the two first pairings is the Cassels--Tate pairing
of the sequence
\begin{equation}\label{induced}
 0\longrightarrow V\xrightarrow{\mathrm{diag}}
 \operatorname{Ind}_{\ker\chi}^{G_\Q}V\xrightarrow{+}V
 \longrightarrow0
\end{equation}
with sum, induced point Kummer and intersection local conditions,
respectively \cite[Example 4.6 and Section 8.2]{Field}. The middle
module is two copies over the quadratic field with the factors
interchanged by the character. In particular $y$ satisfies the dual
kernel condition by local self-duality of both Kummer images.

Choose a scalar cochain $\gamma$ with $d_{\rm coh}\gamma=x\cup_e y$.
It exists by local isotropy and injectivity of the global Brauer
group into the sum of its localizations. We take it unramified off
$2,431,p_i,p_j$. Indeed at any additional odd prime the inputs are
unramified and the restriction to inertia is a character. The only
possible nonzero one is tame quadratic, removed by adding the
quadratic character of that prime. Only finitely many occur.
With $f=(x,0)$ and any admissible local cocycle lift $f_w$ of $x$,
the formula of \cite[Definition 3.2]{MS} gives the local contribution
\begin{equation}\label{compare}
 \inv_w\left(\mathrm{diag}^{-1}(f-f_w)\cup_e y+
                                   \chi\cup\gamma\right).
\end{equation}
In fact $d_{\rm coh}f=\mathrm{diag}(\chi\cup x)$, giving exactly the
displayed correction by the cup rule. At split places take $f_w=f$.
At a good odd place where everything is unramified, lift the Frobenius
value to an unramified cocycle. The invariant is zero by inflation
from the residue group.

We compare this sum for different base products containing $i,j$
and omitting the inserted factor. At the inserted prime and at any
prime whose membership changes, $x$ vanishes locally as a class.
If $x=d_{\rm coh}P$ there, the same coboundary $d_{\rm coh}(P,0)$
works on both bases. At a retained odd prime where $\chi$ is
nonsplit unramified, all rational local units become squares over the
quadratic extension. The ratio of the two bases is a unit, so the
induced conditions agree in the given two-torsion marking. This
also treats 431. At two the ratio defines at most the unramified
quadratic extension and the same argument applies. At infinity
both real and complex first cohomology vanish. Thus identical lifts
work in \eqref{compare}, including its primitive term. The change is
independent of the other factors. Inserting them one at a time
proves \eqref{offset}.
\end{proof}

\subsection{A moving prime and commutators}
First hold any independent set fixed. Consider a new factor $-q$.
At the old places the terms of \eqref{compare} are fixed on each
compatible reduced progression modulo $8\cdot431 P_L$.
This retains nonsplit local terms, in particular at 431 since
$(q/431)=1$ but $(-q/431)=-1$. Write $\tau$ for Frobenius at $q$
and $P=(\tau-1)^{-1}x(\tau)$. The coboundary lift at $q$ gives
\begin{equation}\label{psi}
               \gamma(\tau)+e(P,y(\tau)).
\end{equation}
Indeed the local cup in \eqref{compare} becomes $\chi$ cupped with
the unramified character $\gamma+e(P,y)$, and the ramified character
pairs with its Frobenius bit. This is the local calculation of
\cite[(3.5)--(3.6)]{Morgan}. It also works if a new prime acts by a
transposition and the old row is zero. Then choose any $P$ solving
$(\tau-1)P=x(\tau)$. The ambiguity pairs to zero with $y(\tau)$
since $y(\tau)\in(\tau-1)V$ and the fixed space annihilates this
image.

For $g,h$ fixing $V$, the differential of $\gamma_{ij}$ gives
\begin{equation}\label{comm}
 \gamma_{ij}([g,h])=e(a_i(g),a_j(h))+e(a_i(h),a_j(g)).
\end{equation}
The commutator kills every evaluation and cyclotomic character.
Multiplying $\tau$ on the left by it adds \eqref{comm} to
\eqref{psi}, with the same $P$. Take evaluations supported at $i$
and $j$ respectively with pairing one. This toggles just that entry.
All data factor through a common finite Galois quotient by continuity.
The tests are invariant under conjugacy. For \eqref{psi} this follows
also by substituting $sP+x(s)$ for $P$ under conjugation by $s$ and
using the differential of $\gamma$. Consequently left translations
give equal cardinalities of all bit patterns, and Chebotarev gives
joint uniformity of $v(q)$ on each such progression. The group $S_3$
has two three-cycles and its only quadratic subfield is distinct
from $\Q(\sqrt{-1})$, giving density $1/6$ for $\Qm$.

\subsection{Making every third-vertex change zero}
Choose successive $p_j$ congruent to $1$ modulo eight and every
earlier $p_i$, and to $13$ modulo 431. This last residue is a
nonsquare, so the required transposition is compatible with the
congruences. Indeed the cyclotomic intersection with $F$ is just
the sign field for this modulus. Joint evaluation lets us make the
row zero by prescribing the earlier cocycle values on Frobenius
modulo $(\tau-1)V$. Equation~\eqref{comm} now lets us set all
$\delta_{j;ik}$ on earlier pairs to zero without changing this row.
We must still control $\delta_{k;ij}$ for each \emph{ordered} pair
of distinct earlier indices $k,i$.

Before choosing $p_j$, apply \eqref{induced} with $\chi_k$ the
character of $p_k$ to the base twist by $p_i$. Its common Selmer
space with the twist by $p_ip_k$ is the line on $a_i$.
The sum pairing vanishes on that line by alternation. By the kernel
theorem \cite[Theorem 8.4]{Field}, $a_i$ has a global induced Selmer
lift. Adjust by a coboundary so the projection is exactly the chosen
cocycle and write the lift as
\[
 (a_i,0)+\mathrm{diag}\, b_{k,i},\qquad
                  d_{\rm coh} b_{k,i}=\chi_k\cup a_i .
\]
Avoid the finite ramification of all these lifts when choosing $p_j$.

Use this global cocycle as the cochain lift for the base $p_ip_j$
with second input $a_j$. The primitive in the Cassels--Tate
definition can now be zero. Away from $p_j$ the lift still satisfies
the local conditions. At two, $p_i,p_k$ the new unit is square,
at 431 use the unramified quadratic extension of $\chi_k$, at the
other good odd places use unramified conditions, and the real sign
has not changed. At $p_j$, $\chi_k$ splits by reciprocity and
$a_i$ vanishes locally. The lift has two equal unramified local
classes, represented by $b_{k,i}(\tau)$ modulo $(\tau-1)V$.
Subtract a local coboundary lifting $a_i$. Pairing the discrepancy
with the transverse generator $a_j$ reads exactly this coinvariant
bit, since the two lines pair perfectly. This computes $\delta_{k;ij}$.

For $g,h$ fixing $V$ we have
\[
 b_{k,i}([g,h])=\chi_k(g)a_i(h)+\chi_k(h)a_i(g).
\]
Choose $g$ with character vector the unit at $k$ and all earlier
evaluations zero. Take $h$ with character vector zero and arbitrary
evaluations. This is possible by joint evaluation, since the
characters are independent over $F$ by ramification at their separate
primes. Left translation of $\tau$ by this commutator adds $a_i(h)$
to the block with first index $k$ only. The translations
\eqref{comm} on earlier pairs vanish because all $a_i(g)$ vanish.
Thus we can kill every ordered change while retaining all previous
conditions. In summary, the first commutators set the changes on
earlier pairs, with no constraint on the mixed pairs. The second
commutators set the mixed pairs while fixing the earlier changes.
Both preserve the zero row and the congruences.
The coinvariant tests are conjugacy invariant since they
are the local classes of the indicated lifts on the zero row.
Using one finite Galois quotient retaining the lifts, Chebotarev
supplies the next prime. Induction and \eqref{offset} now give
$H(q)_{ij}=\beta_{ij}+v_{ij}(q)$ on every support. This proves
Proposition~\ref{prescription}.

\section{Minimum distance at the quantum Gilbert--Varshamov rate}\label{sec:gv}

An erasure theorem for an independently chosen set does not protect
against a set chosen after seeing the code. We now bound the minimum
distance. There are two ways to sample the same random matrix in the
prime limit. The erasure ensemble already contains it as a block.
For a finite height bound we sample it directly from rational
pairings, avoiding the sparse condition \eqref{event}.

\subsection{Fixing the classical code first}
Let $C\le\F^n$ be a binary $[n,k]$ code of minimum distance $d(C)$,
where $1\le k\le n$. Put $L_0=C^\perp$ for the ordinary dot product.
For an alternating binary matrix $M$ use the stabilizer labels
\begin{equation}\label{graphcode}
             S_M=\{(x,Mx):x\in L_0\}.
\end{equation}
Symmetry makes this space isotropic. Choose Hermitian Pauli lifts
of a basis. No nonempty product is scalar, so the common positive
projector has trace $2^{n-\dim L_0}=2^k$. This is the graph code of
\cite[Theorem IV.1 and Lemma V.2]{Sch}, with the two coordinate
blocks exchanged. In fact for a full row rank generator $G$ of $C$
and any alternating $k$ by $k$ matrix $J$, the graph with adjacency
\[
             \Gamma=\begin{pmatrix}J&G\\G^t&M\end{pmatrix}
\]
has maximally mixed reference on the first $k$ sites. Vanishing of
both reference coordinates forces the graph vector to be $(0,x)$
with $Gx=0$. Thus the physical stabilizer is exactly \eqref{graphcode}.

For direct sampling choose any independent set of $n$ primes as in
\eqref{edgeless}, now indexed by $[n]$, and put $P_*=\prod_i p_i$.
Before varying $q\in\Qm$ choose either the full matrix or the pair
rule. Respectively these give
\[
 M(q)=B_{[n]}(-q),\qquad\text{or}\qquad
 M(q)_{ij}=B_{\{i,j\}}(-q)_{ij}\quad(i<j),
\]
with symmetric completion and zero diagonal in the second rule.
The first uses a single twist $E^{(-qP_*)}$ over $\Q$. By
\eqref{offset} the matrices differ by a fixed alternating matrix.
Both are uniform in relative prime density by Section~\ref{sec:primes}.
No vanishing of the third-vertex changes is needed.

Call a code \emph{pure to $d$} if no nonidentity Pauli of weight
below $d$ commutes with the stabilizer. This excludes low-weight
stabilizers too. Write $D$ for quantum distance and put
\[
 h(\delta)=H_2(\delta)+\delta\log_2 3,\qquad
 H_2(x)=-x\log_2 x-(1-x)\log_2(1-x).
\]

\begin{theorem}[Distance from one moving prime]\label{gv}
For each $q$ we have $D\le d(C)$. For $1\le d\le d(C)$ the mean
number of nonidentity commuting Pauli labels of weight below $d$,
in the relative prime limit, is
\begin{equation}\label{gvmean}
          2^{k-n}B_n(d),\qquad
          B_n(d)=\sum_{j=1}^{d-1}\binom nj(3^j-1).
\end{equation}
This bounds the probability of failing purity to $d$, hence also
$\Pr(D<d)$.

Fix $0<\delta<1/2$ and $0<r\le1-h(\delta)$. For
$k=\lfloor rn\rfloor$ and $d=\lceil\delta n\rceil$, classical codes
with $d(C)\ge d$ exist for all sufficiently large $n$.
For each such choice the failure probability is
\begin{equation}\label{gvbound}
              O_\delta\!\left(n^{-1/2}
                           2^{-n(1-r-h(\delta))}\right).
\end{equation}
Thus the relative density of primes giving distance at least $d$
tends to one even at the rate boundary.
\end{theorem}

\begin{proof}
A label $(a,b)$ commutes with $S_M$ precisely when $b+Ma\in C$.
For $0\ne b\in C$ the label $(0,b)$ is outside $S_M$ and gives
a logical Pauli, proving the upper bound. Below $d\le d(C)$ no
nonzero label with $a=0$ commutes.

The calculation that follows will also handle finite samples.
The commuting indicator is
\[
     2^{k-n}\sum_{x\in L_0}(-1)^{x\cdot b+x^tMa}.
\]
Fix $a\ne0$ and the support of $(a,b)$. If $x_i=a_i=1$ for some
$i$, toggling $b_i$ interchanges $X$ and $Y$ there and cancels that
term upon summation over $b$. For the remaining $x\ne0$ the two
supports are disjoint. The bit $x^tMa$ is then a nonempty sum of
distinct upper triangular entries and has zero mean sign under
the uniform law. Only $x=0$ survives. Each support of size $j$
has $3^j-1$ labels with $a\ne0$, giving \eqref{gvmean}. Apply
Markov's inequality.

A uniform $k$-space contains each nonzero word with probability
$(2^k-1)/(2^n-1)\le 2^{k-n}$. The expected number of words of
weights $1,\ldots,d-1$ is at most
$2^{k-n}\sum_{j=1}^{d-1}\binom nj$, exponentially small since
$1-r\ge h(\delta)>H_2(\delta)$. For the quantum count the ratio
of successive terms going down from $d-1$ in $\binom nj3^j$ is
$j/(3(n-j+1))$, bounded away from one. Stirling's formula at
$j=\delta n+O(1)$ gives $B_n(d)\ll_\delta 2^{nh(\delta)}/\sqrt n$,
which proves \eqref{gvbound}.
\end{proof}

Kovalev, Dumer and Pryadko \cite[Section V, (24)--(27)]{KDP}
fix a graph and count over classical codes, with a restriction from
the graph-state distance. Here the classical space stays fixed and
the varying prime supplies the graph. The rate is the usual quantum
Gilbert--Varshamov rate. For comparison, \cite[Theorems V.6--V.7]{KLS}
also study a graph ensemble controlling generator weights at growing
sublinear distances. We impose no sparsity condition.

\begin{corollary}[Distance and erasures in the same family]\label{jointgv}
With the rounding and rate of Theorem~\ref{gv}, the conditional
prime ensemble \eqref{event} satisfies, except with probability
bounded by \eqref{gvbound},
\[
        m(R)+m(T)=m(RT)\qquad\text{for every }T\subseteq P,\quad |T|<d .
\]
Conditioning further on purity to $d$ preserves all the limits in
Theorem~\ref{transition}.
\end{corollary}
\begin{proof}
Under \eqref{event} the reference block $G$ is uniform among
full row rank matrices, so $C$ is uniform among $k$-spaces.
The independent physical block $M$ is uniform alternating.
The preceding classical first moment bounds the probability that
$d(C)<d$ by $O_\delta(2^{-n(1-r-H_2(\delta))})$.
For every other $C$, Theorem~\ref{gv} bounds the conditional
failure probability. The erasure equivalence in
Theorem~\ref{erasure} now gives the simultaneous equalities.
Purity has probability $1-o(1)$, so conditioning on it changes
probabilities and expectations of bounded variables by $o(1)$.
For the exponential failure bounds away from the thresholds it
suffices to divide by the probability of purity.
\end{proof}

\subsection{A small exact density}
For $C=\langle11111\rangle$ the syndrome of $(a,b)$ is the class
of $b+Ma$ modulo complementation. Purity to three means that the
fifteen single-qubit errors have distinct nonzero syndromes, since
a collision gives a commuting product. The $Z,X,Y$ syndromes at a
vertex are its singleton, its neighbourhood and its closed
neighbourhood. Degrees zero and four yield a zero syndrome, and
degrees one and three yield a collision with a singleton.
Thus every degree must be two. Conversely on a five-cycle the
syndromes run through all singletons, diagonals and sides, using
complements for the closed neighbourhoods. The label $(e_i,Me_i)$
is logical of weight three since $e_i$ has odd weight.
There are $5!/10=12$ cycles, giving relative density $12/2^{10}=3/256$.

At $q=3$ the pair rule on $(13,241,269,401,853)$ gives the
cycle $1,3,4,2,5,1$.
Using the two descent outputs described in Section~\ref{sec:explicit}
on the ten twists $E^{(-3p_ip_j)}$ gives two-Selmer dimension two
throughout and first pairing ranks
\[
                     0,2,0,2,0,2,2,2,0,0
\]
in lexicographic pair order. The dimensions certify independence
by Section~\ref{sec:primes}. The corresponding Choi graph with
one reference is the wheel of \cite[Section IV]{SW}. We return
to its order-four multiplicities in Section~\ref{sec:explicit}.

\subsection{Finite prime heights for direct sampling}
The full matrix has $\binom n2$ free bits. Sampling all those bits
almost uniformly would be an unnecessarily strong requirement for
distance. The cancellation in the proof of \eqref{gvmean} leaves
only signs that can each be evaluated in a field of bounded degree.

\begin{theorem}[Prime cutoffs]\label{cutoffs}
Use the direct sampling rules of Theorem~\ref{gv} and its asymptotic
parameters. Fix an independent set with $\log P_*\le Bn^2$ and a
classical $C$ of distance at least $d$ before sampling. Here $B$
is fixed and $\log$ denotes the natural logarithm. Such sets exist
with each $p_i$ of $O(n)$ bits for a suitable absolute $B$.

Sample uniformly among $q\in\Qm$ up to $z$ or in $(z,2z]$. The
failure bound \eqref{gvbound}, with the constant allowed to depend
also on $B$, holds as $n$ tends to infinity if
\begin{equation}\label{uncondheight}
                         \log z\ge A n^3
\end{equation}
for a sufficiently large $A$ depending only on $B$.
Under the generalized Riemann hypothesis for Dedekind zeta functions
it suffices that
\begin{equation}\label{grhheight}
                 \log_2 z\ge 2(1-r)n+6\log_2 n .
\end{equation}
For failure $O_{\delta,B}(n^{-1/2})$ alone one can replace $1-r$
in \eqref{grhheight} by $h(\delta)$.
\end{theorem}

We first supply the fixed primes, then prove the analytic estimates
for a single sign. The bounds apply to the code property under
direct sampling. They give neither a height for the simultaneous
Sha prescription of Theorem~\ref{main} nor a search-time guarantee.

\begin{lemma}[Small independent sets]\label{smallpool}
For all sufficiently large $n$ there are $n$ independent primes
$p_i\le 2^{64n}$.
\end{lemma}
\begin{proof}
We give a moment argument in the spirit of
\cite[Proposition 5.5 and Section 5.2]{Smith}.
Let $\mathcal P$ consist of the primes $p\equiv1\bmod4$ with
$(p/431)=-1$. We use the local matrix $A_{ps}$ from
Section~\ref{sec:primes}. For every subset $\mathcal B$ of the
primes in $\mathcal P$ up to $X$ we claim
\begin{equation}\label{discrep}
 \left|\sum_{\substack{p,s\in\mathcal B\\p\ne s}}(-1)^{A_{ps}}\right|
                      \ll X^{2-1/18}.
\end{equation}

Fix a transposition $\tau$ in $\Gal(F/\Q)$ and let
$K_0=F^{\langle\tau\rangle}$, the cubic field of Section~\ref{sec:primes}.
The quotient map $\lambda:V\to V/(\tau-1)V\simeq\F$ is invariant
under $G_{K_0}$. Hence $\chi_p=(-1)^{\lambda(a_p)}$ on this subgroup
is a quadratic character. For $s\ne p$ the unique degree-one prime
over $s$ has Frobenius value $(-1)^{A_{ps}}$, since at that prime
the residual Frobenius is $\tau$. The characters for distinct $p$
are distinct already over $F$ by joint evaluation, which only uses
independence of the cocycles by ramification.

The class number is one. Choose a generator $z_s$ of this prime
ideal positive at the real place and of size $O(s^{1/3})$ at all
embeddings. Multiplication by powers of the positive unit $13-6t$
makes the real size comparable to $s^{1/3}$, and the norm controls
the complex size. Put $D_0=8\cdot431$. On positive principal
generators coprime to $D_0p$, the ideal character $\chi_p$ depends
only on the generator modulo $D_0p\mathcal O_{K_0}$. Indeed the
character is unramified outside $2,431,p$ and infinity. A positive
quotient congruent to one there is a local square at these finite
places by Hensel's lemma, so apply global reciprocity
\cite[Chapter V, Theorem 5.3]{CFT}. Extend the resulting character
of unit residues by zero on nonunits to get $\psi_p$. In particular
$\psi_p(z_p)=0$. For distinct $p,p'$ the product $\psi_p\psi_{p'}$
sums to zero over a complete period modulo $D_0pp'$. Otherwise the
product character would be trivial on the unit residues, hence on
every ideal prime to the modulus since each has a positive generator.
This contradicts surjectivity of the Artin map.

Write $S$ for the sum in \eqref{discrep}. By H\"older,
$|S|^9\le X^8\sum_{p\in\mathcal B}|\sum_{s\in\mathcal B}\psi_p(z_s)|^9$.
Choose signs $\epsilon_p$ removing the absolute values on the ninth
powers. Group the ordered products of nine $z_s$ by value $z$.
Ideal factorization bounds each multiplicity by $9!$, so the sum of
their squares is $O(X^9)$. The products lie in a box of side $O(X^3)$
in integral coordinates. Cauchy--Schwarz gives
\[
 |S|^{18}\ll X^{25}\sum_{z\ {\rm in\ box}}
                 \left|\sum_{p\in\mathcal B}\epsilon_p\psi_p(z)\right|^2 .
\]
Diagonal terms cost $O(X^{10})$. For each off-diagonal pair, tile
by complete cubes of side $D_0pp'$. The boundary contributes at
most $O(X^6 D_0pp')=O(X^8)$ points. Thus $|S|^{18}\ll X^{35}$,
proving \eqref{discrep}.

Start with all the primes in $\mathcal P$ up to $X=2^{64n}$,
numbering $\gg X/\log X$ by the prime number theorem in fixed
progressions. Whenever $|\mathcal B|\gg 3^{-n}X/\log X$ the right
side of \eqref{discrep} is $o(|\mathcal B|^2)$, since $2^{64/18}>9$.
Some vertex has at least $|\mathcal B|/3$ other vertices with
entry zero. Select it and retain only those vertices. After $j$
choices at least $3^{-j}$ of the initial set remain, so the argument
continues for $n$ steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cutoffs}]
Lemma~\ref{smallpool} gives the required height of the fixed primes.
For the chosen prime sample define
\[
 \eta=\max_{\substack{x,a\ne0\\\supp x\cap\supp a=\varnothing}}
      \left|\mathbb E_q(-1)^{x^t M(q)a}\right|,
\]
taking zero for an empty maximum. The proof of \eqref{gvmean}
shows that the sample mean differs from $2^{k-n}B_n(d)$ by at most
$\eta B_n(d)$. Indeed the cancellation for overlapping supports
holds for each $q$ separately and the remaining coefficients have
absolute sum at most one per error.

\smallskip
\noindent\textit{A field of degree 384.}
Orient each cross pair from $\supp x$ to $\supp a$ using symmetry
of the first pairing. In \eqref{psi} we may absorb all old local
terms into $\gamma_{ij}$ by adding quadratic characters.
For clarity, let $\chi_b$ denote the additive character of $\sqrt b$.
At two the only nonsplit case is $-q\equiv5\bmod8$, detected by
$\chi_2(\Fr_q)$. At $p_i,p_j$ the nonsplit bits are
$\chi_{p_i}(\Fr_q),\chi_{p_j}(\Fr_q)$ by reciprocity.
At 431 and infinity the nonsplit cases are constant on $\Qm$,
and $\chi_{-1}(\Fr_q)=1$. Each term in \eqref{compare} is zero
in the split case and fixed for the other local character. Thus
these additions suffice and leave the differential unchanged.

Write $\alpha_i$ for the marked cocycle at $p_i$ in this calculation
and $\widetilde\gamma_{ij}$ for the corrected primitive in the chosen
orientation. Set
\[
 u=\sum_i x_i\alpha_i,\qquad v=\sum_j a_j\alpha_j,\qquad
 \gamma=\sum_{i\in\supp x,\ j\in\supp a}\widetilde\gamma_{ij}.
\]
Then $d_{\rm coh}\gamma=u\cup_e v$ by bilinearity. At
$\sigma=\Fr_q$ the inverse of $\sigma-1$ is linear on $V$.
Summing \eqref{psi} over the cross pairs therefore gives the
desired bit, up to a constant from the chosen rule, as
\begin{equation}\label{compressed}
         \gamma(\sigma)+e((\sigma-1)^{-1}u(\sigma),v(\sigma)).
\end{equation}
Retain the action on $V$ and $\sqrt{-1}$, the values of $u,v$,
and this one primitive. The cocycle laws and
$\gamma(gh)=\gamma(g)+\gamma(h)+e(u(g),g v(h))$
make these data a finite Galois quotient. The first field
$F(\sqrt{-1})$ has degree twelve. The two independent cocycles
supply all $4^2$ translations over it by joint evaluation.
Lifts of $(U,0),(0,W)$ with $e(U,W)=1$ have a commutator fixing
all preceding data and toggling the last bit by \eqref{comm}.
Thus the resulting Galois field $L_1$ has degree $12\cdot4^2\cdot2=384$.
The sign in \eqref{compressed}, extended by zero off the eligible
elements, is a class function by the local calculation. Multiplication
by this commutator reverses it on the eligible elements, giving mean
zero.

\smallskip
\noindent\textit{Prime counts.}
All quadratic subfields of $L_1$ lie in $F(\sqrt{-1})$. Indeed
any quadratic character kills the commutator just constructed.
On the remaining translation kernel $V\oplus V$ it must be invariant
under $S_3$, hence trivial. This observation controls exceptional
real zeros uniformly.

Put $T_0=\log(862P_*)$ and let $D_1^*$ be the absolute discriminant
of $L_1$. Only primes dividing $862P_*$ can ramify, by the choice
of primitives. Thus $\log D_1^*\ll T_0$. In detail, at a prime $p$
of ramification index $e_0$ the different exponent is at most
$e_0-1+e_0\ord_p(e_0)$. Over the unramified part, evaluate the
derivative of an Eisenstein polynomial at a uniformizer. The terms
have distinct valuations modulo $e_0$, so the leading term gives
the bound. Now use $e_0\mid384$. No eligible prime is lost.

By Stark's descent \cite[Lemma 10]{Stark}, a real zero $\beta$ of
$\zeta_{L_1}$ with $1-\beta\le1/(16\log D_1^*)$ is a zero of a
quadratic subfield, since $L_1/\Q$ is Galois. There are only the
three fixed quadratic fields in $F(\sqrt{-1})$, and each zeta
function has a pole at one. Thus any exceptional zero satisfies
$1-\beta\gg1/T_0$ uniformly. Apply Thorner--Zaman
\cite[Theorem 1.1]{TZ} to each conjugacy class of $L_1/\Q$.
For $\log z\ge C_0 T_0$ the secondary logarithmic integral relative
to the main one is $O(\exp(-c\log z/T_0))$ by this zero bound.
The two relative error terms are bounded by the two exponentials
below since the degree is fixed. Under Dedekind GRH use instead
\cite[Corollary 1.2, second inequality]{GM}, whose absolute error
per class is $O(\sqrt z(T_0+\log(2z)))$.
In both cases sum against the sign, cancelling the main terms.
Subtract endpoints for the dyadic range and divide by the sample
size, asymptotic to $z/(6\log z)$ in either range by the fixed
field $F(\sqrt{-1})$. With absolute positive constants this gives
\[
 \eta\ll\begin{cases}
  e^{-c\log z/T_0}+e^{-c\sqrt{\log z}},&\log z\ge C_0T_0,\\
  \log(2z)(T_0+\log(2z))/\sqrt z,&\text{under Dedekind GRH}.
 \end{cases}
\]
Since $T_0=O_B(n^2)$, \eqref{uncondheight} with $A$ large gives
$\eta\ll_B 2^{-(1-r)n}$. The same follows from \eqref{grhheight}
under GRH. At the lower endpoint the numerator is $O_B(n^3)$
and the ratio decreases thereafter for large $n$. The weaker
cutoff similarly gives $\eta\ll_B 2^{-nh(\delta)}$.
Multiplication by the volume bound for $B_n(d)$ proves the theorem.
\end{proof}

\section{Three codes over an explicit common field}\label{sec:explicit}

The small primes in Lemma~\ref{smallpool} need not satisfy the extra
pairing conditions imposed in Section~\ref{sec:primes}. We can use
an arbitrary independent set if we allow a product of signed
auxiliary primes that depends on the cut. Only the rational twist
parameter changes. The quadratic field stays fixed.

\begin{proposition}[Simultaneous correction of the two forms]\label{calibrate}
Let $L$ be an ordered independent set of size $l$ and choose
$\binom l2$ auxiliary primes $q_s\in\Qm$ whose vectors $v(q_s)$
form a basis. For every alternating $H$ there is an affine function
$z$ of the support indicator $u=\1_U$ such that
$z(U)=z(L\setminus U)$ and, for $d_U=\prod_s(-q_s)^{z_s(U)}$,
\[
 B_U(d_U)=H[U],\qquad B_{L\setminus U}(d_U)=H[L\setminus U].
\]
Such auxiliary primes exist on every independent set.
\end{proposition}
\begin{proof}
Joint uniformity in Section~\ref{sec:primes} gives the basis.
Solve the invertible system
\begin{equation}\label{solve}
 \sum_s z_s(U)v_{ij}(q_s)=H_{ij}+\beta_{ij}
       +\sum_{k\ne i,j}(1+u_i+u_k)\delta_{k;ij}\qquad(i<j).
\end{equation}
The right side is affine and unchanged by complement. For endpoints
on the same side, the last coefficient is one just when $k$ lies
on their side. Equation~\eqref{offset} gives both desired entries.
For separated endpoints no entry is required. Using the smaller
endpoint in \eqref{solve} simply fixes a choice on those pairs.
\end{proof}

\subsection{The labels and the curves}
In order from $1$ to $12$ the primes are
\[
 (193,257,281,313,1049,1721,4057,4561,5021,5737,6961,7129).
\]
Thus all three constructions use the field
\[
              K=\Q(\sqrt{208323300714268452175067528916838344437}).
\]
Take $q_1,\ldots,q_{66}$ to be the first 64 primes of $\Qm$ in
increasing order followed by its 66th and 73rd primes, $2579,2803$.
For each code the reference is site one. The following descriptions
specify $I$, the matrix $H$, and a partition of the labels into
sites. Let $Y(X)$ be the union of the parts for sites in $X$.
For the two CSS codes, extra zero columns represent isolated graph
vertices grouped with the reference. These are product states and
contribute no entropy. We use the conventional code descriptions
in \cite[Tables 3.1, 3.2 and 3.4]{Gottesman} up to site permutation
and local gates.

\smallskip
\noindent\textbf{Five-qubit code.}
Take $I=\{1,\ldots,6\}$ and $H$ as in \eqref{event} for the wheel
with hub 1 and rim $2,3,4,5,6$ in cyclic order. Site $i$ has labels
$\{i,i+6\}$ and $c=4$. The physical stabilizers have labels
$(x,Cx)$ for even $x$ on the rim, where $C$ is the cycle adjacency
matrix. Indeed the hub coordinates must vanish. The cyclic shifts of
$10010$ span this even space since the step-two edges form a cycle.
They give $XZZXI$ and its translates, the five-qubit checks.

\smallskip
\noindent\textbf{Steane code.}
Take $I=\{1,\ldots,4\}$ and the fundamental graph of the systematic
matrix with extra columns $14,13,11,7,0,0,0,0$. Integers encode
column bits with row one least significant. Sites are $1,\ldots,8$
in order with labels $9$ through $12$ attached to site one, and $c=2$.
The unpadded rows have weight four and pairwise overlap two, hence
span a self-dual code. Shortening at 1 leaves the last three rows.
After deletion of column 1 their seven columns are precisely the
nonzero binary triples. In the uniform superposition description,
both the $X$ and $Z$ checks on the physical sites are therefore those
of the Steane code.

\smallskip
\noindent\textbf{Shor code.}
Take $I=\{1,2,3\}$ and extra columns $7,1,1,2,2,4,4,0,0$.
Sites are in order $4,1,2,3,5,6,7,8,9,10$, with labels $11,12$
attached to 4, and $c=2$. In the uniform superposition the first
three basis bits $a,b,c'$ are repeated on triples $(1,5,6)$,
$(2,7,8)$ and $(3,9,10)$ of labels. The reference label 4 holds
their parity. A Hadamard there gives the two logical words
$2^{-3/2}(\ket{000}\pm\ket{111})^{\otimes3}$, paired with the
reference basis.

\begin{theorem}[Explicit twists]\label{examples}
Use the constant $z_0$ and site masks $z_i$ of Table~\ref{tab:masks},
where the low bit corresponds to $q_1=3$. For every subset $X$ set
\begin{equation}\label{curves}
 U=I\triangle Y(X),\qquad z=z_0+\sum_{i\in X}z_i,\qquad
 A_X=E^{\left(P_U\prod_{s=1}^{66}(-q_s)^{z[s]}\right)} .
\end{equation}
Addition is binary exclusive or and $z[s]$ is bit $s$ counted from
one. Then $h_K(A_X)=cS(X)$ for each code's Choi state. All twenty
three-site cuts of the five-qubit encoding have rank zero and
two-primary group $(\Z/4\Z)^{12}$.
\end{theorem}

\begin{table}[ht]
\caption{Hexadecimal masks in \eqref{curves}. Row 0 is the constant,
row 1 toggles the reference, and the remaining rows toggle physical
sites in the stated order.}\label{tab:masks}
\centering\small
\begin{tabular}{r@{\quad}ccc}
\toprule
 & Five-qubit & Steane & Shor\\
\midrule
0&\texttt{19f2e86c85760796d}&\texttt{056345b23c5cbf124}&\texttt{3b514b9124276927e}\\
1&\texttt{1c6654217fbf68149}&\texttt{0eacdafc3b9e97e74}&\texttt{117c9d721f486073b}\\
2&\texttt{32b5ff49381b350a8}&\texttt{1a668479899bcbd95}&\texttt{20e8ef3bbaab35aa9}\\
3&\texttt{04bcf5187c3450139}&\texttt{1f39bfeeacaa3de3b}&\texttt{1a668479899bcbd95}\\
4&\texttt{24bde2434ee3afce4}&\texttt{3a94ed8f84b719366}&\texttt{1f39bfeeacaa3de3b}\\
5&\texttt{3aa8af5ca1ffd2e6a}&\texttt{2e163e02bb22028a8}&\texttt{2e163e02bb22028a8}\\
6&\texttt{347a136fd48c70256}&\texttt{0b2cf2cc55aed90c9}&\texttt{0b2cf2cc55aed90c9}\\
7& &\texttt{3c8ebb1ac5145dbe0}&\texttt{3c8ebb1ac5145dbe0}\\
8& &\texttt{28d37b30b180fed3d}&\texttt{28d37b30b180fed3d}\\
9& & &\texttt{1b854af6d09e6df02}\\
10& & &\texttt{1e290fccca54b6f82}\\
\bottomrule
\end{tabular}
\end{table}

For the five-qubit reference the support is $U=\{2,3,4,5,6,7\}$.
Adding the first two rows gives the mask \texttt{0594bc4dfac96f824}
and the resulting multiplicity is four.
Adding all site rows to any mask leaves it unchanged, as the
complement symmetry predicts.

\begin{proof}
We give the finite descent procedure and its outputs so the calculation
can be repeated from the printed data. All twelve primes satisfy
$p_i\equiv1\bmod4$ and $(p_i/431)=-1$. For a rational twist parameter
$D$ use PARI/GP 2.15.4 \cite{PARI} on
\[
 \texttt{ellrank(elltwist(ellinit([1,-1,1,-9,-8]),D))}.
\]
Write the output as $[r_0,R_0,s,\text{points}]$. Use only the pair
$(R_0+s,s)$. The first entry is the two-Selmer dimension since
there is no rational two-torsion. The second is the dimension of
$\Sha[2]/2\Sha[4]$, the rank of the first pairing by the kernel
theorem and the Kummer sequences. Indeed all point classes lift
and the image from four-Selmer maps onto $2\Sha[4]$.
No determination of the Mordell--Weil rank by point search is needed.

Put $d_0=1$, $d_s=-q_s$ for $1\le s\le66$.
The following loops use lexicographic order on pairs and triples.
Appendix~\ref{app:data} records every pair reading and triple witness.
\begin{enumerate}
\item For $0\le s\le66$ and $i<j$, take $D=d_s p_i p_j$.
All $4422$ first entries are two. For $s=0$ this proves independence
by the local matrix $A$. Record half the second entry as the bit
$w_s(i,j)$, since an alternating plane has rank zero or two.
Thus $\beta=w_0$ and $v(q_s)=w_s+w_0$. Binary elimination gives
rank 66 for the 66 differences.
\item For each $i<j<k$ find an index $0\le s\le48$ with output pair
$(3,0)$ for $D=d_s p_ip_jp_k$. All 220 triples have such a witness.
The entire alternating form then vanishes. By \eqref{offset},
$\delta_{k;ij}=w_s(i,j)$ and the two other entries are obtained by
permutation. One witness per triple suffices.
\item Solve \eqref{solve} at $I$ to obtain row 0 of the table.
For row $i>0$ solve it at $I\triangle Y(\{i\})$ and add row 0.
Affineness gives \eqref{curves} on every cut.
\end{enumerate}
Now apply Proposition~\ref{calibrate} and Lemma~\ref{cut}.
The wheel calculation in Theorem~\ref{saturation} proves the last
assertion. The descents certify these particular curves. The
five-cycle at $q=3$ in Section~\ref{sec:gv} uses its own ten
pair descents. Neither calculation enters the general theorems.
\end{proof}

\begin{table}[ht]
\caption{$N_i$ counts physical triples with $\ell(T)=i$.
$a_j$ counts nontrivial undetected errors of weight $j$.
Omitted weights have count zero.}
\label{tab:errors}
\centering
\begin{tabular}{lrrrrrrr}
\toprule
Code & $N_0$ & $N_1$ & $N_2$ & $a_3$ & $a_5$ & $a_7$ & $a_9$\\
\midrule
Five-qubit &0&0&10&30&18&0&0\\
Steane &28&0&7&21&126&45&0\\
Shor &54&30&0&39&207&333&189\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:errors} follows by forming the two principal submatrices
for each $X$ in \eqref{curves}, summing their binary ranks, and
applying \eqref{lost} and \eqref{enumerator}. For instance, for the
five-qubit code each physical triple has $\ell=2$ and $S(T)=3$.
It supports exactly three undetected nontrivial errors and no proper
subset supports one. For Shor, every triple that fails correction
has optimal overlap $1/2$. For Steane the seven failing triples
have overlap $1/4$. Thus even at the same distance the three
arithmetic families distinguish different amounts of lost information.

\appendix
\section{Descent data for the twelve primes}\label{app:data}

For Theorem~\ref{examples}, read $w_0,\ldots,w_{66}$ across rows in
hexadecimal. Bits run from the least significant in lexicographic
pair order $(1,2),(1,3),\ldots,(11,12)$. The second block lists
decimal witness indices $s$ in lexicographic triple order, twenty
per line. Each specifies a descent with output pair $(3,0)$.

For example $w_0(1,2)=0$ and $w_1(1,2)=1$. The first witness is
$s=1$, so the form for $-3p_1p_2p_3$ vanishes. The change on the
first pair when inserting $p_3$ is therefore $\delta_{3;12}=1$.
This illustrates why the auxiliary correction is needed.

\begingroup
\fontsize{10}{10.5}\selectfont
\begin{verbatim}
050933071af6271b8  204947fb85472eab9  31a18d7513bb404ef  3229ebc887709d673
0dc9f1f94f0dd22c5  2fb5dd34604bbde00  1228106898cd097ff  27a4590f8c6b05487
140eda0246f8eee77  2359125f901ec774a  22b5ecbcf54a86714  3f6f710481f74782a
1d29aeeafaa2520f2  334ef7f65219b797f  1dae570cbb3370de9  236131d699d1089c8
28ceb81631961ad71  1a8f19e5eebd770f8  0fecdeff9d86c7e0e  22c191dd102e73f0a
1bb8400d4e66232f6  3450c237b7fc131f8  077f19749b29c962d  010b0a3023d7ff176
37038e95032ad1869  342931c6a90210bbf  359fb1960554eb7c6  384ca50642cc2e161
3aec5ea8ed6634ff0  311110db6d9dae83b  2bba218e0cee661e7  31b21179d34e3af6b
166d31a351584fe88  14186d04432116019  128c5dd0427d688a0  028ef4943ffe1aaee
15e22eab69f2d553e  32e53e4bcc15bc1dc  232900cf5f6a37284  1bbdd79879c25c34c
0fc3394db1f9d51e7  02fb5ee7f4683fb6f  31871718933d14daa  33d6c2ac0625b0c11
259bba2da29dde5a7  299eb5751aa989eb9  1438c9388216669aa  39668b7e5722ea068
3309c40deca2e9a67  16a469b3a213fe462  39d5c3466e58a4622  20f63f85536de82f8
081ffa53dad23be4c  071de01012205a81a  24bbf44b7d5a41171  38ac4977049a2dd57
391486604ac4d99de  137aed7454aa84a6c  1846379eb033c8be6  1d4538ad2d5240ab2
0f096539f17c43ce0  0968f63ced91913cb  3acae5ce2f5ceaf2e  2b66e55faaeec3fbf
04df8dce0d49b6a98  0a066909c72376e55  10aea9f0f10f6f58c

 1  1 10 12  9  0  5  6  0  9  2 14 10 15  4  4  2 14 11  1
 4 10  2 18  2  2  9 31  9  4  4  0  1  6  9  2  0 27 17  6
 4  5 13  5 21 44  2  0 34  2  1  1 14 13 14  4  6  2  6 14
11 14  2 13 17  3  4 48  5 12  4  5 16  3  2  3  5 15  8  7
 2 14  4 22  4  8  6  8 10  2 21  4 12  1  8  3 12  5  4  8
 3  0 11 29  4  5 17 15  9  2  0  0  3 12  6 11  0  2 10  0
 2  7  6  0  0  9  2  6 11  1  4  1  4  2 25  1  6 36 17  8
 1  8  2  1  3  5  9  3  1  1  7 11  7 15 14 16 11 23 10  8
 0 11 10  4  7  1 12  1 10 31  0  3  8 10 10  1 17  2 10  8
 5  0 28  8  1  1  8  2 10  2 39  6  1 12  6  0 12  3  8  3
 0  8 13  2  0  3  5  7  0  0  3 26  2  2 15  0  4  1  5  6
\end{verbatim}
\endgroup

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}